\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=29mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newsavebox{\statementbox}
\newenvironment{resultbox}{\par\nopagebreak\addvspace{6pt}\noindent
\setlength{\fboxsep}{6pt}\setlength{\fboxrule}{.4pt}%
\begin{lrbox}{\statementbox}\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}\begin{theorem}}%
{\end{theorem}\end{minipage}\end{lrbox}\fbox{\usebox{\statementbox}}\par\smallskip}

\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\newcommand{\op}{\operatorname{Op}}
\newcommand{\diag}{\operatorname{diag}}
\allowdisplaybreaks
\title{A Szeg\H{o}-type law for individual singular values of weighted Fourier blocks}
\author{Sultan Zhanakhmetov\\\small Independent researcher, Almaty, Kazakhstan}
\date{January 1, 2027}
\begin{document}
\maketitle
\begin{abstract}
Let $N$ consecutive rows and $N$ consecutive columns of a unitary discrete Fourier matrix of order $M\ge 2N$ form a square block, with $N/M\to\rho\in(0,1/2]$. We compare its ordered singular values before and after weighting the rows and columns by the square roots of positive continuous functions. For index fractions above $\rho$, where the singular values are exponentially small, the logarithmic change in each squared singular value is asymptotic to the time average of the sum of the two log weights along a closed orbit. The error tends to zero uniformly for fractions bounded away from $\rho$ on this side, including the smallest level, where the orbit contracts to a point. We also obtain a local logarithmic gap formula. A finite displacement identity fixes the ordering, and a sign constraint on consecutive eigenvectors determines the phase increment. The comparison uses an inverse singular value problem and requires no asymptotic normalization of the unweighted levels.
\end{abstract}
\section{Which samples influence a small singular value?}\label{sec:1}
Suppose that a Fourier measurement retains a block of consecutive frequencies and a block of consecutive times. If the gain is changed near the ends of either block, how much does the smallest singular value change? What if the index grows proportionally to the block size? The answer depends on the part of the block visited by a classical trajectory. At the bottom only the central gain survives.

Let $M\ge 2N$, $N/M\to\rho\in(0,1/2]$. Set
\[
 h=2\pi/M,\quad a_N=Nh/2,\quad c_N=\cos a_N,\qquad
 a=\pi\rho,\quad c=\cos a .
\]
Here $h$ is the angular mesh. For $0\le j,l<N$ write
\[
 y_j=j-(N-1)/2,\quad x_j=hy_j,\quad t_j=(j+1/2)/N,\qquad
 A_{jl}=M^{-1/2}\exp(\ii h y_j y_l).
\]
Translating the block and centering the coordinates only multiply rows and columns by unit complex numbers. The resulting diagonal matrices commute with the gains, so neither operation changes the singular values. Complex conjugation also allows either sign convention for the discrete Fourier transform.

For $\nu=1,2$ let $w_\nu:[0,1]\to(0,\infty)$ be continuous and write
\[
 W_\nu=\diag(w_\nu(t_j)),\qquad
 \lambda_k(w_1,w_2)=\sigma_k(W_1^{1/2} A W_2^{1/2})^2,
 \qquad 1\le k\le N .
\]
We order singular values from largest to smallest. We abbreviate $\lambda_k(w,1)$ to $\lambda_k(w)$ and $\lambda_k(1,1)$ to $\lambda_k$. For one weight we use $W=\diag(w(t_j))$ and $b=\log w$. In this notation $w$ multiplies sample power and $\sqrt w$ multiplies amplitude. Thus a constant row weight doubles every $\lambda_k$ if its value is two. Our question is how to replace that constant by an effective gain when $w$ varies across the block. We use $s_k=(k-1/2)/N$ to locate a level.

\subsection*{The measure at a level}
Put $B(x)=\cos x-c$, $E_*=1-c^2$. For $0<E<E_*$ set
\[
 X=\arccos(c+E/(1+c)),\qquad p(x)=\arccos(E/B(x)-c),\quad |x|\le X,
\]
\[
 v(x)=B(x)\sin p(x)=\sqrt{((1+c)B(x)-E)(E+(1-c)B(x))},
 \qquad T=\int_0^X\frac{\dd x}{v(x)}.
\]
The number $T$ is a quarter period. Define $E=E(s)$ by
\begin{equation}
 s=1-\frac1{a\pi}\int_0^X p(x)\dd x,\qquad \rho<s<1. \tag{1}
\end{equation}
The right side increases from $\rho$ to $1$ with derivative $T/(a\pi)$, since $\partial_E p=-1/v$ and $p(X)=0$. The square root at $X$ gives an integrable singularity. 

The action integral in (1) counts the part of phase space above the energy $E$. Its normalization will follow from the finite matrix in Section~\ref{sec:3}. To read off the averaging measure we need a second coordinate, the signed travel time from the center,
\[
 t(x)=\int_0^x\frac{\dd y}{v(y)},\qquad
 \Omega=\frac{\pi}{2T},\qquad \theta(x)=\frac{\pi}{2}+\Omega t(x).
\]
We distinguish $t(x)$, which ranges from $-T$ to $T$, from the sample positions $t_j$ in $[0,1]$. The angle increases from $0$ to $\pi$ along this half of the trajectory. A uniform average in angle places more mass where motion is slower. In sample coordinates the probability is given by
\[
 \mu_s(b)=\frac1{2T}\int_{-X}^X b\left(\tfrac12+\tfrac{x}{2a}\right)\frac{\dd x}{v(x)},
 \qquad \mu_1(b)=b(1/2).
\]
These probabilities depend continuously on $s$ by $x=X\sin r$ and contraction of the support at $s=1$. We count from the top, so the corresponding fraction from the bottom is $1-s$.

\begin{resultbox}\label{main}
Let $w_1,w_2$ be fixed strictly positive continuous functions on $[0,1]$. For every $0<\delta<1-\rho$, uniformly in $s_k=(k-1/2)/N\ge\rho+\delta$,
\[
 \log\frac{\lambda_k(w_1,w_2)}{\lambda_k}
 =\mu_{s_k}(\log w_1+\log w_2)+o(1).
\]
For a single weight this reads
\begin{equation}
 \frac{\lambda_k(w)}{\lambda_k}
 =\exp\{\mu_{s_k}(\log w)\}(1+o(1)). \tag{2}
\end{equation}
\end{resultbox}
For singular values themselves the exponent is halved. The estimate allows $N-k$ to stay bounded or to grow. It gives no rate and makes no assertion in a shrinking neighborhood of the transition $s=\rho$.

\subsection*{A block of eight samples}
Take $N=8$, $M=32$ and $w(t)=1+3t^2$. The two levels in Figure~\ref{fig:small} use the same eight samples. What changes is the interval on which the limiting measure averages the log gain. To reproduce the calculation, solve (1) at $s=s_k$, then use the density in the sample variable $y$,
\[
 \frac{\dd\mu_s}{\dd y}=\frac{a}{T v(2a(y-1/2))},
 \qquad |y-1/2|<X/(2a),
\]
with zero density outside. The factor $2a$ in the change of variable is essential for mass one.
\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{example.pdf}
\caption{The limiting measures evaluated at two fractions for $N=8$. Dots mark the eight sample positions. The integrable peaks are clipped at height six.}\label{fig:small}
\end{figure}

\begin{center}
\small
\begin{tabular}{rrrrr}\toprule
$k$&$s_k$&Support of $\mu_{s_k}$&$\exp\mu_{s_k}(b)$&$\lambda_k(w)/\lambda_k$\\\midrule
4&.4375&$[.03375,.96625]$&1.84665&1.81058\\
8&.9375&$[.32102,.67898]$&1.75785&1.72114\\\bottomrule
\end{tabular}
\end{center}
The final column comes from a direct singular value decomposition. The neighboring column uses only the orbit. At this size the difference is visible, especially in relation to the small difference between the two predicted gains. Section~\ref{sec:8} compares larger blocks.

\subsection*{Notation and proof strategy}

\begin{center}
\begin{tabular}{ll}\toprule
Notation & Role in the proof\\\midrule
$J,H$ & commuting tridiagonal matrix and its staggered form\\
$f_k,\psi_k$ & real unit vectors before and after staggering\\
$E_k,E(s)$ & finite level of $H$ and its limit\\
$X,p,v,T$ & turning point, momentum, speed and quarter period\\
$\Omega,\theta$ & angular frequency and angle along the orbit\\
$\tau$ & limiting gap for $\log\lambda_k$\\
$b,b_l$ & log weight and its Fourier coefficients in orbit angle\\
$\nu,z$ & weight index and exponent in the deformation $w_\nu^z$\\
$g,c_*$ & Fourier series and its exponential in the local problem\\
$R,\mathcal T_\tau$ & relative diagonal spectrum and limiting inverse\\\bottomrule
\end{tabular}
\end{center}
\paragraph{Strategy.}
First we match the tridiagonal and singular value labels exactly. The orbit fixes the mass of one eigenvector but leaves a possible ambiguity in the number of oscillations between neighbors. Sections~\ref{sec:4} and~\ref{sec:5} remove that ambiguity and compute the gap. Section~\ref{sec:6} proves (2) by constructing an approximate eigenvector of the inverse problem. Section~\ref{sec:9} treats the relative Fourier phase of the two weights.

\section{Ordering the finite spectrum}\label{sec:2}
The commuting tridiagonal construction belongs to the periodic prolate literature \cite{grun,jain,xu,dir}. We need a particular ordering and a quantitative relation between adjacent levels. We derive both to keep track of the phases in the weighted problem.

Put $B_N(x)=\cos x-c_N$. Take $J$ real symmetric with
\[
 J_{jj}=-c_N\cos x_j,\qquad J_{j,j+1}=\tfrac12 B_N(x_j+h/2).
\]
The two exterior links vanish. Direct division of $(JA)_{jl}$ by $A_{jl}$ gives
\[
 \cos x_j\cos x_l\cos(h/2)-\ii\sin x_j\sin x_l\sin(h/2)
 -c_N(\cos x_j+\cos x_l).
\]
Symmetry gives $JA=AJ$. Positive interior links imply simplicity by the three-term recurrence. Choose real orthonormal eigenvectors $f_k$ in decreasing order of the eigenvalues of $J$. Then $Af_k=\alpha_k f_k$ and $\alpha_k\ne0$ by the Vandermonde determinant.

Simplicity gives a common basis, but it does not tell us which vector carries the $k$th singular value. We next prove that the labels agree by starting at small mesh and ruling out every adjacent crossing.
\begin{lemma}[Finite ordering]\label{order}
The phase of $\alpha_k$ is $\ii^{k-1}$ and $|\alpha_1|>\cdots>|\alpha_N|$.
\end{lemma}
\begin{proof}
\smallskip\noindent\textbf{Step 1. Start at small mesh.}
Keep $N$ and the prefactor $M^{-1/2}$ fixed while varying $h$ continuously from zero to $2\pi/M$. In this deformation $a_N=Nh/2$ and $c_N=\cos a_N$ vary with $h$. The matrix $J$ tends to $-I$, so we first remove this scalar degeneracy. Expanding each cosine gives
\[
 \lim_{h\to0}\frac{J+I}{h^2}f(j)
 =\kappa_N f(j)+\delta_j(f(j+1)-f(j))
 +\delta_{j-1}(f(j-1)-f(j)),
\]
where $\delta_j=(j+1)(N-1-j)/4$ and $\kappa_N=(2N^2-1)/8$ is the common row sum of the limit. Here $\delta_{-1}=\delta_{N-1}=0$. To see the constant row sum, add the two links to $N^2/8+y_j^2/2$, the limiting diagonal.

On $y^m$ the first differences start with $\pm my^{m-1}$ and the second terms agree. Since $\delta_j-\delta_{j-1}=-y_j/2$ and $\delta_j+\delta_{j-1}=-y_j^2/2+O_N(1)$ as polynomials, the coefficient of $y^m$ after subtracting the row sum is
\[
 -m/2-m(m-1)/4=-m(m+1)/4 .
\]
Symmetry and invariance of the spaces of polynomials of degree at most $m$ now identify the limiting unit vectors as the discrete orthonormal polynomials $P_m$ on the $y_j$, in increasing degree. The limiting eigenvalues are simple. We may choose $f_k\to P_{k-1}$ and reflection parity $(-1)^{k-1}$ persists for positive $h$ by simplicity.

To extract the first nonzero power, take $m=k-1$ and project $Af_k$ onto $P_m$. In the Taylor expansion of the exponential, the term of degree $l$ contains the factor $\av{P_m,y^l}$. All $l<m$ terms vanish exactly, while $\av{P_m,f_k}\to1$. Consequently
\[
 \alpha_k\sim M^{-1/2}\frac{(\ii h)^m}{m!}
 \av{P_m,y^m}^{\,2}.
\]
Reflection of the input index takes $A$ to its complex conjugate. Applying this identity to the real vector $f_k$ of parity $(-1)^m$ gives $\overline{\alpha_k}=(-1)^m\alpha_k$. Thus $\ii^{-m}\alpha_k$ is real. Its leading coefficient is positive and invertibility keeps it from changing sign.

\smallskip\noindent\textbf{Step 2. Exclude vanishing boundary factors.}
Let $D=\diag(e^{\ii x_j})$, $(Sf)_j=f(j+1)$ with zero extension, and $e$ be the last coordinate vector. With $\xi_l=M^{-1/2}e^{\ii h(y_{N-1}+1)y_l}$ we have $AD=SA+e\xi^t$. In the $f$ basis, writing $D_{il}=\av{f_i,Df_l}$ and likewise for $S$,
\begin{equation}
 \alpha_i D_{il}-\alpha_l S_{il}=f_i(N-1)\xi^t f_l,\qquad
 K_i=D_{ii}-S_{ii}=\frac{f_i(N-1)\xi^tf_i}{\alpha_i}. \tag{3}
\end{equation}
It follows that $K_i>0$ for small positive $h$. To continue this sign, both factors in the numerator of (3) must stay nonzero.

The endpoint entry $f_i(N-1)$ cannot be zero, since the last row of the eigenvalue equation would force the preceding entry to vanish and then all the others. For the second factor extend the exponential sum to all integers,
\[
 \widehat f_i(r)=M^{-1/2}\sum_{l=0}^{N-1}e^{\ii h(r-(N-1)/2)y_l} f_i(l).
\]
In particular $\widehat f_i(N)=\xi^tf_i$. The computation of $JA=AJ$ applies to every integer output index, because the links at the ends of the summation interval vanish. Hence $\widehat f_i$ satisfies the same recurrence outside the block. At $r=N$ the backward link is zero. The next $N-1$ forward links are
\[
 \tfrac12(\cos(a_N+lh)-\cos a_N)
 =-\sin((N+l)h/2)\sin(lh/2),\qquad 1\le l<N .
\]
They are nonzero since $(N+l)h<2\pi$. A zero at $N$ would propagate up to $2N-1$. The coefficient matrix for these $N$ values is a Vandermonde matrix on distinct nodes up to invertible diagonal factors. This would give $f_i=0$, a contradiction. Thus $K_i>0$ throughout the deformation.

\smallskip\noindent\textbf{Step 3. Exclude crossings.}
Parity gives $D_{i,i+1}=\ii d$, $S_{i,i+1}=u=-S_{i+1,i}$ for real $d,u$. Set $r=|\alpha_{i+1}/\alpha_i|$. Since $\alpha_{i+1}=\ii r\alpha_i$, the left sides of (3) for the pairs $(i,i+1)$ and $(i+1,i)$ are respectively
\[
 \ii\alpha_i(d-ru),\qquad \alpha_i(u-rd).
\]
The right sides multiply to $\alpha_i\alpha_{i+1}K_iK_{i+1}$, because their matrix is rank one. Dividing by $\ii r\alpha_i^2$ yields
\begin{equation}
 (d-ru)(d-u/r)=-K_iK_{i+1}. \tag{4}
\end{equation}
Thus $r=1$ is impossible. Since $r<1$ initially, the ordering persists, $\lambda_i=|\alpha_i|^2$, and
\begin{equation}
 r+r^{-1}=\frac{d^2+u^2+K_iK_{i+1}}{du},\qquad du>0. \tag{5}
\end{equation}
\end{proof}

\section{The orbit and the distribution of mass}\label{sec:3}
We determine the energy selected by a growing index and the time spent at each position. Weak convergence on the whole orbit will let us discard small neighborhoods of the turning points before using local waves.

Let $P=\diag((-1)^j)$, $\psi_k=Pf_k$, $H=-PJP-c_N^2 I$. Its diagonal is $c_N B_N(x_j)$, its links are $B_N(x_j+h/2)/2$, and its eigenvalues $E_k$ increase with $k$. The corresponding classical function is
\[
 H_0(x,p)=B(x)(c+\cos p),\qquad -a\le x\le a,\quad p\in\R/2\pi\Z .
\]
For a periodic function of momentum $\chi=\sum \chi_l(x)e^{\ii lp}$ write
$\op_h(\chi)=\sum \chi_l(x)S^l$ on the whole integer lattice. Here negative shifts are backward shifts and vectors are extended by zero.

A trace computation will locate a level, but it averages over all eigenvectors. To isolate one vector we use its eigenvalue equation twice, first to restrict its position and momentum and then to determine its distribution along that curve.
\begin{lemma}[Energy and unique limiting measure]\label{mass}
If $s_k\to s\in(\rho,1]$, then $E_k\to E(s)$ with $E(1)=E_*$. For smooth symbols compactly supported in position,
\[
 \lim\av{\psi_k,\op_h(\chi)\psi_k}=
 \frac1{4T}\int_{-X}^X
 \frac{\chi(x,p(x))+\chi(x,-p(x))}{v(x)}\dd x
\]
when $s<1$. For $s=1$ the limit is $\chi(0,0)$.
\end{lemma}
\begin{proof}
\smallskip\noindent\textbf{Step 1. Count states.}
For each fixed integer $m\ge0$, expand $N^{-1}\operatorname{tr}H^m$ in closed paths of length $m$. Only $O(m)$ starting sites are within $m$ steps of an endpoint. Elsewhere replacing every link and diagonal by its value at the initial site costs $O_m(h)$ per site. The closed paths select the constant Fourier coefficient of $H_0^m$ in the limit. Summing over the initial site gives a Riemann sum in position. By linearity, for any polynomial $P_0$ we obtain
\[
 \lim_{N\to\infty}\frac{1}{N}\operatorname{tr}P_0(H)
 =\frac{1}{4\pi a}\int_{-a}^a\int_{-\pi}^{\pi}
 P_0(H_0(x,p))\dd p\dd x .
\]
The spectra are uniformly bounded, so polynomial approximation gives weak convergence of their empirical measures. At fixed $x$ the region $H_0>E$ has momentum length $2p(x)$ for $|x|<X$ and zero otherwise. Its normalized area is therefore $(a\pi)^{-1}\int_0^X p(x)\dd x$, the upper tail in (1). At $E=0$ the momentum length is $2(\pi-a)$ almost everywhere, so the positive energies correspond to fractions above $\rho$. Strict increase in (1) identifies the interior quantiles. At $s=1$, the limiting measure gives positive mass arbitrarily close to $E_*$, while the row sum bound gives $E_N\le 1-c_N^2+O(h)$. This also identifies the endpoint limit.

\smallskip\noindent\textbf{Step 2. Obtain a probability on phase space.}
The bound $\|\op_h(\chi)\|\le\sum_l\|\chi_l\|_\infty$ permits diagonal subsequence extraction for smooth tests on a fixed compact neighborhood of the block, by truncating the Fourier series and approximating coefficients uniformly. The rule
\[
 \chi_l(x)S^l d_m(x)S^m=\chi_l(x)d_m(x+lh)S^{l+m}
\]
gives $\op_h(\chi)^*\op_h(\chi)=\op_h(|\chi|^2)+O_\chi(h)$ in norm. Hence any limit is positive on squares. For a nonnegative test use a cutoff equal to one near the block times $\sqrt{\chi+\eps}$ and let $\eps\downarrow0$. Positivity and mass one give a probability supported on $[-a,a]\times(\R/2\pi\Z)$.

\smallskip\noindent\textbf{Step 3. Determine the probability.}
Let $\mu$ be a subsequential limit. Extend $H$ to the integer lattice by the same trigonometric formulas. The two boundary links vanish, so $\psi_k$ extended by zero remains an eigenvector. The leading symbol is $H_{0,N}=B_N(x)(c_N+\cos p)$. The forward and backward coefficients $B_N(x\pm h/2)/2$ differ from $B_N(x)/2$ by $O(h)$ in $C^1$. Applying the product rule to the squared residual gives
\[
 0=\lim\|(H-E_k)\psi_k\|^2
 =\int |H_0-E(s)|^2\dd\mu .
\]
Here and below one may insert position cutoffs equal to one on a neighborhood of the block. Thus $\mu$ is supported on the energy level.

To find the distribution on this level, use $\av{\psi_k,[H,\op_h(\chi)]\psi_k}=0$. In the commutator the zeroth-order products cancel. Each $O(h)$ coefficient error above is multiplied by a first difference or is itself differenced, so its contribution is $O_\chi(h^2)$. Taylor expansion of the terms from $H_{0,N}$ has a remainder of the same order, since the Fourier coefficients of the smooth test and its derivatives decay rapidly. Dividing by $h/\ii$ and only then taking the limit yields
\[
 \int(\partial_p H_0\,\partial_x\chi-\partial_x H_0\,\partial_p\chi)\dd\mu=0 .
\]
This order of operations requires no rate of convergence of $N/M$ to $\rho$.

For $0<E<E_*$ the two graphs $\pm p(x)$ join at $\pm X$ into a single smooth closed curve. The velocity in position has magnitude $v$, and $\partial_x H_0$ is nonzero at the turns. In time coordinates the last identity says the distributional derivative of the measure is zero. The unique probability is uniform time on the period $4T$, with no atoms at the turns. At $E_*$ the level set in the block is a singleton. Every subsequence therefore gives the same limit.
\end{proof}

\section{The phase increment between neighbors}\label{sec:4}
An interior wave gives the phase at one level only up to a constant. Reflection fixes that constant modulo sign. A discrete Wronskian then bounds the increment, and orthogonality across two steps turns the bound into an equality.

The local formula below is needed only on an interval kept strictly inside the two turns. This restriction lets us prove it by propagating a pair of oscillating solutions, with a bound that remains valid near every zero of their real combination.
\begin{lemma}[Interior wave and accumulated error]\label{wave}
Let $s_k\to s\in(\rho,1)$ and $I=[-\sigma,\sigma]\subset\operatorname{int} I_+\subset I_+\subset(-X,X)$ be fixed symmetric compact intervals with $\sigma>0$. Use $E_k,c_N,B_N$ in the definitions of $p,v$ to obtain $p_k,v_k$, and put $P_k(x)=\int_0^x p_k(y)\dd y$. Up to signs,
\begin{equation}
 \psi_k(j)=A_k\left[v_k(x_j)^{-1/2}
 \cos\big(P_k(x_j)/h+\phi_k\big)+O_I(h)\right],
 \quad A_k/\sqrt h\longrightarrow T^{-1/2}. \tag{6}
\end{equation}
The phases are $0$ modulo $\pi$ for even vectors and $\pi/2$ modulo $\pi$ for odd vectors. Locally we may choose $\phi_{k+1}-\phi_k=-\pi/2$. The error bound is uniform for a common lower bound $\eta>0$ on $B_N,\sin p_k$ on $I_+$ and common bounds on three derivatives there, with fixed intervals.
Even and odd here refer to reflection about the center of the staggered vector $\psi_k$. We take $A_k>0$ and allow the sign of each eigenvector to be chosen accordingly.
\end{lemma}
\begin{proof}
\smallskip\noindent\textbf{Step 1. Residual at one site.}
Write $\omega=v_k^{-1/2}$ and $Y^\pm(x)=\omega(x)e^{\pm\ii P_k(x)/h}$. After removing the central exponential, the forward and backward values of $Y^+$ are
\[
 e^{\pm\ii p_k}\left(\omega\pm h \omega'+\tfrac{\ii h}2p_k'\omega\right)+O_I(h^2).
\]
The corresponding links are $B_N/2\pm hB_N'/4+O(h^2)$. The constant term in $(H-E_k)Y^+$ vanishes by the dispersion relation. The linear term is
$\ii h(v_k \omega'+v_k'\omega/2)=0$.
Taylor's inequality bounds both residuals by $C h^2$, where $C$ depends only on the stated bounds. For small $h$ every stencil used on $I$ lies in $I_+$.

A local residual of size $h^2$ does not by itself estimate the solution after $O(1/h)$ iterations. In ordinary coordinates the transfer matrices need not be near the identity. We therefore measure each pair of adjacent values in the basis given by the two waves.
\smallskip\noindent\textbf{Step 2. Transport the error.}
Write $\ell_j^+=B_N(x_j+h/2)/2$, $\ell_j^-=\ell_{j-1}^+$ and
\[
 D_j=\begin{pmatrix}
 (E_k-c_N B_N(x_j))/\ell_j^+&-\ell_j^-/\ell_j^+\\1&0
 \end{pmatrix},\qquad
 Y_j=\begin{pmatrix}Y^+(x_j)&Y^-(x_j)\\Y^+(x_{j-1})&Y^-(x_{j-1})\end{pmatrix}.
\]
The determinant has modulus $2\omega(x_j)^2\sin p_k(x_j)+O_I(h)$, bounded below. Division of the residual by $\ell_j^+$ and multiplication by $Y_{j+1}^{-1}$ give
\[
 \|Y_{j+1}^{-1}D_jY_j-I_2\|\le C_I h^2 .
\]
To propagate the estimate, set
\[
 \mathbf y_j=(\psi_k(j),\psi_k(j-1))^t,\qquad
 \mathbf k_j=Y_j^{-1}\mathbf y_j .
\]
The recurrence $\mathbf y_{j+1}=D_j\mathbf y_j$ gives
$\mathbf k_{j+1}=(Y_{j+1}^{-1}D_jY_j)\mathbf k_j$.
For small $h$ the inverse step differs from the identity by at most $2C_I h^2$ as well. Iterating in either direction over at most $2\sigma/h+2$ steps gives
\[
 \|\mathbf k_j-\mathbf k_{j_0}\|
 \le\left((1+2C_Ih^2)^{|j-j_0|}-1\right)\|\mathbf k_{j_0}\|
 =O_I(h)\|\mathbf k_{j_0}\|.
\]
Multiplication by $Y_j$ costs a bounded factor. The estimate measures the error relative to the overall amplitude and remains valid at a zero of the cosine.

\smallskip\noindent\textbf{Step 3. Fix the initial pair.}
The real wave in (6) has two free constants, its amplitude and phase. Reflection fixes the phase because $\omega$ is even and $P_k$ is odd. We therefore choose the initial pair at the center and then apply Step 2 in both directions.

For even $N$ the central sites lie at $\pm h/2$. According to parity we use a cosine or a sine and choose the scale to match the entry at $h/2$. Reflection then gives the value at $-h/2$ exactly. Both choices are stable because $P_k(h/2)/h=p_k(0)/2+O_I(h^2)$ and $p_k(0)$ stays in a compact subset of $(0,\pi)$.

For odd $N$ there is a site at zero. An odd vector vanishes there, so the sine wave can be scaled to match the next site at $h$, where $\sin(P_k(h)/h)$ stays away from zero. For an even vector, scale the cosine wave to match at zero. In the equation at zero the two neighboring values agree and the two links coincide. Dividing the residual from Step 1 by the sum of these links bounds the error at $h$ by $O_I(h^2)$ times the scale. In every case a zero scale would force two adjacent zeros and hence the zero vector. Since the parities alternate, successive signs can be chosen to give the phase increments stated in the lemma.

\smallskip\noindent\textbf{Step 4. Normalize.}
The equation fixes the shape of the wave but permits an arbitrary scalar. The mass on any fixed interior interval of positive length fixes this scalar. To evaluate that mass, write the square of the cosine as half the sum of one and the cosine of the doubled phase.
For the doubled phase, consecutive increments stay away from $0,2\pi$ and their total variation is bounded. Writing $e^{\ii u_j}=(e^{\ii u_{j+1}}-e^{\ii u_j})/(e^{\ii(u_{j+1}-u_j)}-1)$ gives bounded partial sums by summation by parts, also with smooth bounded amplitudes of bounded variation. Hence the mass on $I$ is
$(A_k^2/h)(\tfrac12\int_I v^{-1}\dd x+o(1))$. Lemma \ref{mass} gives its limit and proves (6).
\end{proof}

The local phases just obtained are determined separately at each energy. To compare neighboring vectors, we must rule out an additional full oscillation between their phases. The next lemma uses a sign restriction on every link of the finite chain.
\begin{lemma}[One step]\label{step}
For $s_k\to s\in(\rho,1)$,
$(E_{k+1}-E_k)/h\to\Omega=\pi/(2T)$.
\end{lemma}
\begin{proof}
\smallskip\noindent\textbf{Step 1. A sign on every link.}
Write $\psi=\psi_k$, $\varphi=\psi_{k+1}$ and set
\[
 \mathcal W_j=\psi(j)\varphi(j+1)-\varphi(j)\psi(j+1),
 \qquad Q=(H-E_k I)(H-E_{k+1} I).
\]
There is no eigenvalue strictly between the two roots of this quadratic polynomial. Consequently $Q$ is positive semidefinite and its kernel is exactly the span of $\psi,\varphi$. The first two values determine any vector in this span. Indeed the determinant of the endpoint pairs is
\[
 \psi(0)\varphi(0)\frac{E_{k+1}-E_k}{\ell_0^+}\ne0
\]
by the first row of the recurrence. The last two values have the same property by reflection.

If $\mathcal W_j=0$, some nonzero vector in the kernel vanishes at $j,j+1$. Split it into its parts strictly to the left and right of these two zeros. The pieces have zero cross term since $Q$ has bandwidth two. Each piece has zero quadratic form and hence lies in the kernel. Each also vanishes on an endpoint pair, so both must be zero. This proves that every $\mathcal W_j$ is nonzero.

For interior $j$ the kernel vector $\psi(j)\varphi-\varphi(j)\psi$ vanishes at $j$. Its values at $j-1$ and $j+1$ are $-\mathcal W_{j-1}$ and $\mathcal W_j$. Splitting at this single zero leaves exactly one interaction between the two pieces, say $v_-$ and $v_+$. Because $Q_{j-1,j+1}=\ell_j^-\ell_j^+$, we obtain
\[
 -\mathcal W_{j-1}\mathcal W_j\ell_j^-\ell_j^+
 =\av{v_-,Qv_+}
 =-\tfrac12(\av{v_-,Qv_-}+\av{v_+,Qv_+})\le0 .
\]
Positive links and nonvanishing determinants give the same sign on every link.

\smallskip\noindent\textbf{Step 2. Bound the increment.}
On a link inside $I$ let $\vartheta_1,\vartheta_2$ be the phases of the two waves in (6) at the left site. Both momenta converge uniformly to $p$, so at the right site the phases are $\vartheta_1+p+o_I(1)$ and $\vartheta_2+p+o_I(1)$. In the determinant we use
\[
 \cos\vartheta_1\cos(\vartheta_2+p)-\cos\vartheta_2\cos(\vartheta_1+p)
 =\sin p\sin(\vartheta_1-\vartheta_2).
\]
Since $\phi_k-\phi_{k+1}=\pi/2$, substitution of (6) gives
\[
 \frac{\mathcal W_j}{A_k A_{k+1}}
 =\frac{\sin p(x_j)}{v(x_j)}
 \cos\left(\frac{P_{k+1}(x_j)-P_k(x_j)}h\right)+o_I(1).
\]
The argument of this cosine vanishes at the center. On the right half its absolute value increases with mesh increments $O_I(E_{k+1}-E_k)=o(1)$ because $\partial_E p=-1/v$ there. If the absolute value exceeded $\pi/2$ by a fixed amount, the mesh would sample a negative cosine bounded away from zero as well as a positive one near the center. This contradicts Step 1. Thus the limsup at $\sigma$ is at most $\pi/2$. Integrating the momentum derivative from zero to $\sigma$ gives
\[
 \limsup (E_{k+1}-E_k)/h
 \le\frac{\pi}{2\int_0^\sigma v^{-1}\dd x}.
\]
Let $\sigma\uparrow X$ after taking the limsup.

\smallskip\noindent\textbf{Step 3. Use two steps.}
Take a subsequence with $(E_{k+2}-E_k)/h\to L\in[0,2\Omega]$.
Use the time coordinate $t(x)$ from Section~\ref{sec:1}. The phase difference tends to $-\pi-Lt(x)$ on $I$, while the sum phase averages to zero as in Step 4 of Lemma \ref{wave}. Cauchy--Schwarz and Lemma \ref{mass} make the contribution outside $I$ arbitrarily small as $\sigma\uparrow X$. Orthogonality now gives
\[
 0=-\frac1{2T}\int_{-T}^T\cos(Lt)\dd t
 =-\frac{\sin(LT)}{LT}
\]
with the continuous value at zero. Only $L=2\Omega$ is possible. Both single increments have limsup at most $\Omega$, so both converge to $\Omega$.
\end{proof}

\section{Local weight matrices and logarithmic gaps}\label{sec:5}
We now use the increment twice. It identifies the weight matrix seen by a moving group of indices and evaluates the three quantities in (5). Write $\av{u}_s=(2T)^{-1}\int_{-X}^X u(x)\dd x/v(x)$ for position averages.

For $\rho<s<1$ recall the angle $\theta(x)$ from Section~\ref{sec:1}. Its inverse $x(\theta)$ on $[0,\pi]$ extends by even reflection and period $2\pi$. Set
\[
 F(\theta)=w\left(\tfrac12+\frac{x(\theta)}{2a}\right),\qquad
 \widehat F_m=\frac1{2\pi}\int_{-\pi}^{\pi} F(\theta)e^{-\ii m\theta}\dd\theta .
\]
In particular $\widehat{\log F}_0=\mu_s(\log w)$. The position is smooth in time through each turn by the smooth Hamilton equations and time reversal.

The inverse problem in Section~\ref{sec:6} will apply the weight matrix to trial vectors supported on a fixed number of nearby indices. Each such vector has an image on the entire index set, so convergence of a fixed square submatrix alone would leave an uncontrolled tail.
\begin{lemma}[Convergence of columns]
\label{columns}
For $s_k\to s\in(\rho,1)$, signs as in (6), and fixed integers $r,l$,
\begin{equation}
 \av{f_{k+r},W f_{k+l}}\longrightarrow \widehat F_{r-l}. \tag{7}
\end{equation}
For each fixed $l$ convergence holds in $\ell^2(\Z)$ over $r$, padding missing entries by zeros.
\end{lemma}
\begin{proof}
\smallskip\noindent\textbf{Step 1. Compute a single entry.}
Put $\Phi_i=P_i/h+\phi_i$ and let $I=[-\sigma,\sigma]$ stay strictly inside the turns. Since $PWP=W$, the inner product is unchanged when we replace the two vectors by their staggered versions. For a fixed displacement $j$, Lemma~\ref{step} gives
\[
 (E_{k+j}-E_k)/h\longrightarrow j\Omega .
\]
For $j<0$ this follows by summing the same increments backwards. The derivative of the action with respect to energy is $-t(x)$ in the limit, uniformly on $I$. Thus
\[
 \Phi_{k+r}(x)-\Phi_{k+l}(x)
 =-(r-l)\big(\Omega t(x)+\pi/2\big)+o_I(1)
 =-(r-l)\theta(x)+o_I(1).
\]
The product of the cosines also contains their sum phase. Its increments tend uniformly to $2p(x)$ away from zero and $2\pi$. They have bounded total variation on $I$. The summation by parts in Lemma~\ref{wave} therefore makes this term vanish after multiplication by $h$. For continuous $w$ we first approximate it uniformly by a smooth function. The error in an inner product of unit vectors is bounded by the uniform error.

\smallskip\noindent\textbf{Step 2. Restore the turns.}
Because $t_j=1/2+x_j/(2a_N)$ and $a_N\to a$, the nonoscillatory part of the sum on $I$ converges to
\[
 \frac{1}{2T}\int_I w\left(\tfrac12+\frac{x}{2a}\right)
 \cos((r-l)\theta(x))\frac{\dd x}{v(x)} .
\]
The omitted sum is bounded in absolute value by $\|w\|_\infty$ times the product of the two tail norms. By Lemma~\ref{mass}, their squared limits are the mass outside $I$, which tends to zero as $\sigma\uparrow X$. The substitution $\dd\theta=\Omega\,\dd x/v(x)$ now gives the full limit
\[
 \frac{1}{\pi}\int_0^\pi F(\theta)\cos((r-l)\theta)\dd\theta
 =\widehat F_{r-l}.
\]
The last equality uses even extension in angle. It does not require $w$ to be symmetric about the central sample.

\smallskip\noindent\textbf{Step 3. Control the entire column.}
Let $u_N$ be the padded column in (7) and $u(r)=\widehat F_{r-l}$. By orthonormality and the already proved diagonal limit applied to $w^2$,
\[
 \|u_N\|_2^2
 =\sum_{i=1}^N|\av{f_i,W f_{k+l}}|^2
 =\av{f_{k+l},W^2 f_{k+l}}
 \longrightarrow \frac1{2\pi}\int_{-\pi}^\pi |F|^2\dd\theta
 =\|u\|_2^2 .
\]
The last step is Parseval's identity. Coordinate convergence on finite sets and the bound $\|u_N\|_2\le\|w\|_\infty$ imply weak convergence by density. Expanding $\|u_N-u\|_2^2$ now gives convergence to zero. This also proves convergence on every fixed finite linear combination of columns.
\end{proof}

We can now evaluate the three finite quantities in (5). The term from the shift $S$ requires special care because it changes both the parity factor and the argument of the wave.
\begin{resultbox}[Logarithmic spacing]\label{gap}
For $s_k\to s\in(\rho,1)$ define
\[
 K=\av{\cos x+\cos p}_s,\quad
 d_*=-\av{\sin x\cos\theta}_s,\quad
 u_*=\av{\sin p\sin\theta}_s .
\]
Then
\begin{equation}
 \log\frac{\lambda_k}{\lambda_{k+1}}\longrightarrow
 \tau(s)=2\operatorname{arcosh}
 \frac{K^2+d_*^2+u_*^2}{2d_*u_*}>0. \tag{8}
\end{equation}
If $k<N$ and $k/N\to1$, the gap tends to infinity.
\end{resultbox}
\begin{proof}
\smallskip\noindent\textbf{Step 1. Diagonal terms.}
In the staggered basis $PDP=D$ while $PSP=-S$. The test for a forward shift is $e^{\ii p}$, whose average over the two momenta is $\cos p$. Lemma~\ref{mass} therefore yields
\[
 K_k,K_{k+1}\longrightarrow\av{\cos x+\cos p}_s=K.
\]
Within the orbit $\cos x+\cos p=B(x)+E/B(x)>0$, so $K$ is positive.

\smallskip\noindent\textbf{Step 2. The multiplication term.}
By reflection the cosine part of $D_{k,k+1}$ is zero. Applying Lemma~\ref{columns} to the sine part gives
\[
 d=\av{f_k,\diag(\sin x_j)f_{k+1}}
 \longrightarrow\av{\sin x\cos\theta}_s=-d_* .
\]
Here the sampled function $\sin(2a_N(t-1/2))$ converges uniformly to its counterpart with $a$. On $x>0$ the cosine of $\theta$ is negative, and both factors change sign under reflection. Hence $d_*>0$.

\smallskip\noindent\textbf{Step 3. The shift term.}
The sign from staggering is important. With the boundary value set to zero,
\[
 u=\av{f_k,S f_{k+1}}=-\sum_{j=0}^{N-2}\psi_k(j)\psi_{k+1}(j+1).
\]
On an interior interval the phase of the second wave increases by $p(x_j)+o(1)$ under the forward shift. Its phase relative to the first wave at the same site tends to $-\theta(x_j)$. The phase difference in the product is therefore $p-\theta$ in the limit. The sum phase averages out by the argument of Lemma~\ref{columns}. For $0<\sigma'<\sigma<X$ and small $h$, a discarded index $|x_j|>\sigma$ satisfies $|x_{j+1}|>\sigma'$. The shifted tail is thus controlled by the mass outside the smaller interval, and both radii can tend to $X$ after the spectral limit. It follows that
\[
 u\longrightarrow-\av{\cos(p-\theta)}_s
 =-\av{\cos p\cos\theta}_s-\av{\sin p\sin\theta}_s .
\]
Since $p(-x)=p(x)$ and $\theta(-x)=\pi-\theta(x)$, the first integrand is odd for the even measure $\dd x/v(x)$. Its integral vanishes. The second integrand is positive in the interior, giving $u\to-u_*<0$.

\smallskip\noindent\textbf{Step 4. Recover the gap.}
Write $\tau_k=\log(\lambda_k/\lambda_{k+1})$. Since $r=e^{-\tau_k/2}$, the left side of (5) equals $2\cosh(\tau_k/2)$. The limit of the right side exceeds two because $K^2+(d_*-u_*)^2>0$. The ordering lemma selects the positive branch in (8).

When $s_k\to1$, Lemma~\ref{mass} instead gives $K_k,K_{k+1}\to2$. Cauchy--Schwarz bounds $|d|$ by $\|\diag(\sin x_j)f_k\|$, which tends to zero by concentration at the origin. Since $|u|\le1$ and $du>0$, (5) forces $r\to0$.
\end{proof}

\paragraph{Uniform consequences.}
By subsequence compactness the gaps are bounded below by some $\gamma_\delta>0$ for all large $N$, $s_k\ge\rho+\delta$, $k<N$. On compact subintervals of $(\rho,1)$ the convergence to the continuous function in (8) is uniform. For fixed $l$ and $s_k\to s<1$ in this region,
$\lambda_{k+l}/\lambda_k\to e^{-l\tau(s)}$.
Summing the lower gap bound from $\rho+\delta/2$ and using $\|A\|\le1$ gives $\lambda_k\le e^{-c_\delta N}$ on the stated range. Conversely $\lambda_N\ge e^{-C_\rho N}$ for large $N$. Indeed after diagonal phases the unscaled matrix is Vandermonde on $e^{\ii hj}$. The Lagrange numerator has coefficient sum in absolute value at most $2^{N-1}$ and the denominator at node $j$ has modulus at least
$(2h/\pi)^{N-1}j!(N-1-j)!$ by $Nh\le\pi$. Stirling's bounds and $Nh\to2a>0$ give the claim.

\section{From local columns to an ordered level}\label{sec:6}
The finite inverse can have exponentially large norm. We place the inverse diagonal directly on a finitely supported trial sequence. This permits two successive limits without a uniform bound on that inverse.

\subsection{The local equation}
Fix an interior limit $s$ and a deformation exponent $0\le z\le1$. We begin with a smooth log weight $b=\log w$. Its Fourier coefficients along the orbit are
\[
 b_l=\frac1{2\pi}\int_{-\pi}^{\pi}
 b\left(\tfrac12+\frac{x(\theta)}{2a}\right)e^{-\ii l\theta}\dd\theta ,
 \qquad b_0=\mu_s(b).
\]
In particular $\log F^z$ has coefficients $z b_l$. We identify sequences on $\Z$ with Fourier series in $e^{\ii\theta}$, so that multiplication by $F^z$ has the matrix in (7) with weight $w^z$. Write $\tau=\tau(s)$ and let $\mathcal T_\tau$ multiply coefficient $l$ by $e^{\tau l}$. Its domain consists of the sequences $a$ for which $(e^{\tau l}a_l)_l$ is square summable.

For an index $l$ steps away from $k$, the relative inverse eigenvalue tends to $e^{\tau l}$. This suggests solving the following limiting equation with $\Lambda=e^{z b_0}$ and a nonzero vector $c_*$.
\[
 F^z c_*=\Lambda\mathcal T_\tau c_* .
\]
\paragraph{Why use an exponential?}
Formally the diagonal multiplier converts a convolution into the convolution of the two transformed sequences. Taking $c_*=\exp(g)$ would then reduce the equation to
\[
 \mathcal T_\tau g-g=z(\log F-b_0),\qquad
 g_0=0,\quad g_l=\frac{z b_l}{e^{\tau l}-1}\quad(l\ne0).
\]
The constant equation is the reason for choosing $\log\Lambda=z b_0$. The other coefficients have nonzero denominators because the logarithmic gap is positive.

\paragraph{Justifying the exponential.}
The operator $\mathcal T_\tau$ is unbounded on $\ell^2$. To justify the formal computation we choose a space in which the series for the exponential converges before and after the operator is applied. Put
\[
 \eta_l=\max(1,e^{\tau l}),\qquad
 \|u\|_\eta=\sum_{l\in\Z}\eta_l |u_l|.
\]
Since $\eta_{l+m}\le\eta_l\eta_m$, absolute summation gives
$\|u*v\|_\eta\le\|u\|_\eta\|v\|_\eta$ for convolution. The map $\mathcal T_\tau$ is bounded from this space into ordinary $\ell^1$. For each index $l$,
\[
 (\mathcal T_\tau(u*v))_l
 =\sum_m e^{\tau m}u_m\,e^{\tau(l-m)}v_{l-m}
 =((\mathcal T_\tau u)*(\mathcal T_\tau v))_l .
\]
For both signs of $l\ne0$ we have $\eta_l|g_l|\le |b_l|/(1-e^{-\tau})$. Smoothness gives $\sum_l|b_l|<\infty$. The convolution series $\exp(g)=\sum_{j\ge0} g^{*j}/j!$, with $g^{*0}$ the unit mass at zero, therefore converges in the weighted norm. Continuity into $\ell^1$ gives
\[
 \mathcal T_\tau\exp(g)
 =\sum_{j\ge0}\frac{(\mathcal T_\tau g)^{*j}}{j!}
 =\exp(\mathcal T_\tau g)
 =e^{-z b_0} F^z \exp(g).
\]
The last equality is pointwise in the angle variable. The resulting vector $c_*$ is nonzero. If $c_*^{(m)}$ retains the coefficients $|l|\le m$, then
\[
 \|c_*^{(m)}-c_*\|_2+
 \|\mathcal T_\tau(c_*^{(m)}-c_*)\|_2
 \le 2\sum_{|l|>m}\eta_l |(c_*)_l|\longrightarrow0 .
\]
This is the precise approximation needed to return to finite matrices.

\subsection{An eigenvalue near the predicted center}
The next step constructs an actual spectral point. Its label will be proved separately. The direction of inversion matters because one diagonal factor can magnify small errors in a long column.
In the $f_i$ basis, let $U$ represent $W^z$ and set $R=\diag(\lambda_i/\lambda_k)$. The row Gram matrix divided by $\lambda_k$ is $U^{1/2}RU^{1/2}$. Its inverse $\mathcal K_N=U^{-1/2}R^{-1}U^{-1/2}$ satisfies
\[
 (\mathcal K_N-\Lambda^{-1}I)U^{1/2}a
 =U^{-1/2}(R^{-1}a-\Lambda^{-1}Ua).
\]
This choice of trial vector makes $R^{-1}$ act directly on $a$. Applying it to $Ua$ instead would require a bound on the entire column with exponentially varying weights.

Suppose $s_k\to s\in(\rho,1)$ and take $a=a_N^{(m)}$ to be $c_*^{(m)}$ centered at $k$. At fixed $m$, the first term in parentheses uses only $2m+1$ ratios. After recentering and padding with zeros, (8) gives $R^{-1}a\to\mathcal T_\tau c_*^{(m)}$ in norm, and Lemma~\ref{columns} gives $Ua\to F^z c_*^{(m)}$ in norm. The bounds on $U^{\pm1/2}$ are uniform because $w$ is positive and continuous. Applying the spectral theorem to the residual divided by the trial norm therefore gives, for some $C_w$ independent of $N,m$ and all sufficiently large $m$,
\[
 \limsup_{N\to\infty}\operatorname{dist}(\Lambda^{-1},
 \operatorname{spec} \mathcal K_N)
 \le C_w\frac{\|\mathcal T_\tau c_*^{(m)}-\Lambda^{-1}F^z c_*^{(m)}\|_2}
 {\|c_*^{(m)}\|_2}.
\]
As $m\to\infty$, the numerator tends to zero by the local equation and the truncation estimate, while the denominator tends to $\|c_*\|_2>0$. No bound on $\|R^{-1}\|$ enters this limit.

For $s_k\to1$ use the single vector $a=e_k$. Lemma \ref{mass} gives $\|(U-w(1/2)^z I)e_k\|\to0$ and $R^{-1}e_k=e_k$. Thus for fixed $z$, uniformly in the indicated range, there exists a log eigenvalue within $o(1)$ of
\begin{equation}
 L_k(z)=\log\lambda_k+z\mu_{s_k}(\log w). \tag{9}
\end{equation}
Indeed failure of uniformity would give a sequence admitting one of the two converging subsequences just treated. Taking logarithms is legitimate since the target relative values stay in a compact subset of $(0,\infty)$.

\subsection{Keeping the label}
Existence of a spectral point near each target does not by itself identify its index. We follow the ordered list from the unweighted problem over finitely many small increments in $z$.
\begin{lemma}[Continuation of labels]\label{label}
Suppose that for each fixed $z\in[0,1]$ the preceding existence assertion holds on $s_k\ge\rho+\delta/2$, with centers $\log\lambda_k+z\varphi(s_k)$ for a continuous $\varphi$ on that interval. Suppose ordered log eigenvalues are uniformly Lipschitz in $z$ and equal the centers at zero. Then on $s_k\ge\rho+\delta$ the approximating eigenvalue can be taken to be the $k$th.
\end{lemma}
\begin{proof}
Uniform continuity and Theorem \ref{gap} give adjacent center separations at least $\gamma>0$ for all large $N$ on the larger range. Choose a fixed finite mesh from zero to one so that both centers and ordered levels move by less than $\gamma/5$ per step. At its finitely many points the maximum existence error is $o(1)$. If labels are known at one step, the previous neighbors $k-1,k+1$ remain strictly on opposite sides of the new target interval of radius $o(1)$. Indeed, writing $l_i(z)$ for the ordered log levels and $L_i(z)$ for the centers, at consecutive mesh points $z,z'$ the induction hypothesis gives
\[
 l_{k-1}(z')-L_k(z')\ge\gamma-2\gamma/5-o(1),\qquad
 l_{k+1}(z')-L_k(z')\le-\gamma+2\gamma/5+o(1).
\]
The two losses correspond to motion of a level and motion of a center. Ordering leaves only $k$ available. At $N$ only $N-1$ is needed. Dropping the first index of the larger range after each step costs a bounded number of indices. The smaller range remains covered. The same argument reaches any prescribed final $z$.
\end{proof}
To apply the lemma let $\beta_w=\|\log w\|_\infty$. For $z,z'\in[0,1]$ the entrywise inequalities for the diagonal powers give the quadratic form bounds
\[
 e^{-\beta_w|z-z'|}A^*W^z A\ \le\ A^*W^{z'}A\
 \le\ e^{\beta_w|z-z'|}A^*W^z A .
\]
Consequently the Lipschitz bound is $\|\log w\|_\infty$ by the order of quadratic forms for $A^*W^z A$ and min--max. This proves (2) for smooth log weights. Uniform approximation of $\log w$ changes both the log eigenvalue and the predicted shift by at most the uniform approximation error each. This proves (2) in full.

\section{Consequences and limits of the comparison}\label{sec:7}
The probability measure in (2) is symmetric about $1/2$. Thus $w(t)=\exp(c_0(t-1/2))$ gives relative change $1+o(1)$ throughout the range, while $w(t)=e^t$ gives $e^{1/2}(1+o(1))$. More generally multiplying weights adds their leading log shifts.

\begin{figure}[ht]
\centering\includegraphics[width=.97\linewidth]{orbit.pdf}
\caption{At $\rho=1/4$ the interval contributing to the average shrinks toward the central sample. The curves on the right are integrals of the log weights from (1)--(2), with no spectral data used.}
\end{figure}
For every sequence $J_N=o(N)$ of nonnegative integers, Theorem \ref{main} gives
\[
 \max_{0\le j\le J_N}
 \left|\frac{\lambda_{N-j}(w_1,w_2)}{\lambda_{N-j}\,w_1(1/2)w_2(1/2)}-1\right|
 \longrightarrow0 .
\]
This follows from continuity at $s=1$, including the case of a fixed number of levels from the bottom.

At the other end $E\downarrow0$ and $X\uparrow a$. On compact subintervals of $(-a,a)$ the speed tends to $B(x)\sin a$. The reciprocal of this limit has a nonintegrable singularity at either endpoint. Hence $T\to\infty$, interior compact sets carry vanishing probability and $\mu_s$ tends to $(\delta_0+\delta_1)/2$ by symmetry. This concerns the limiting measures as $s\downarrow\rho$ after the spectral limit. It does not extend the uniform estimate into the transition.

\section{Numerical checks}\label{sec:8}
The small levels can be far below double precision. We compute the unweighted row Gram matrix directly from the finite geometric sum,
\[
 (AA^*)_{jl}=\frac{\sin(\pi N(j-l)/M)}{M\sin(\pi(j-l)/M)}
 \quad(j\ne l),\qquad (AA^*)_{jj}=N/M .
\]
For a row weight we multiply it on both sides by $W^{1/2}$. The tests use $2N+42$ decimal digits for these eigenvalue calculations. We solve (1) by a scalar root search and integrate with $x=X\sin r$ in double precision. The errors below are computed values minus predictions. No coefficients are fitted.

\begin{table}[htbp]
\caption{Single-weight log shifts at $M=4N$. Each prediction uses the same level fraction as the corresponding measured shift.}\label{tab:one}
\begin{center}
\small\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{rr rrr rrr}
\toprule
 & &\multicolumn{3}{c}{$w_1(t)=1+3t^2$}&\multicolumn{3}{c}{$w_2(t)=1+t$}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}
$N$&$k$&Log shift& Prediction&Error&Log shift&Prediction&Error\\\midrule
80&64&.575189&.576827&$-.001638$&.393842&.394172&$-.000330$\\
80&72&.565703&.567670&$-.001967$&.399099&.399446&$-.000347$\\
80&79&.558539&.560868&$-.002329$&.404010&.404373&$-.000363$\\
80&80&.557638&.560024&$-.002386$&.404735&.405100&$-.000365$\\
120&96&.575530&.576626&$-.001097$&.394058&.394278&$-.000220$\\
120&120&.558288&.559887&$-.001599$&.404978&.405221&$-.000243$\\\bottomrule
\end{tabular}
\end{center}
\end{table}
The rows with $k=N$ in Table~\ref{tab:one} illustrate why the finite endpoint fraction matters. Even for $k=N$ the prediction uses $s_N=1-1/(2N)$ rather than replacing $\mu_{s_N}$ immediately by its point mass limit.
At $k=4N/5$ the first error times $N$ is approximately $-.130,-.131,-.132$ for $N=40,80,120$. For comparison the gap uses $k/N$, midway between the two level fractions.
\begin{center}
\begin{tabular}{rrrr}\toprule
$N$&$k$&$\log(\lambda_k/\lambda_{k+1})-\tau(k/N)$&Error times $N^2$\\\midrule
40&32&$-5.845\cdot10^{-4}$&$-.935$\\
80&64&$-1.460\cdot10^{-4}$&$-.934$\\
120&96&$-6.488\cdot10^{-5}$&$-.934$\\\bottomrule
\end{tabular}
\end{center}
These data suggest different error scales for the two comparisons. Neither rate is used in the proofs. As a separate finite check, the accompanying script tests positivity of $K_i$, constant Wronskian sign and (5) for $N=15,16,55,56$ and $M/N=2,3,4$. At $N=56$, $M/N=4$ the largest discrepancy between gaps computed by (5) and direct diagonalization was about $4\cdot10^{-22}$ at 110 decimal digits.

\section{Two independent weights}\label{sec:9}
Two weights act in different singular vector bases. The phase from Section~\ref{sec:2} rotates one of the two local symbols by a quarter period. We retain this rotation while solving the coupled problem and show why it disappears from the leading shift.

\subsection*{Proof of Theorem \ref{main} for two weights}
We prove uniformly on the same range that
\begin{equation}
 \log\frac{\lambda_k(w_1,w_2)}{\lambda_k}
 =\mu_{s_k}(\log w_1)+\mu_{s_k}(\log w_2)+o(1). \tag{10}
\end{equation}
\smallskip\noindent\textbf{Step 1. Keep the phase.}
Take smooth log weights $b_\nu=\log w_\nu$ and deform both by the exponent $z\in[0,1]$. Write $U,V$ for the matrices of $W_1^z,W_2^z$ in the $f_i$ basis. Put $\Pi=\diag(\ii^{j-1})_{j=1}^N$, $\widetilde V=\Pi V\Pi^*$. After division by $\sqrt{\lambda_k}$ and right multiplication by $\Pi^*$ the weighted matrix becomes
\[
 U^{1/2}R^{1/2}\widetilde V^{1/2},\qquad
 L=\widetilde V^{-1/2}R^{-1/2}U^{-1/2}
\]
where $L$ is its inverse. Along $s_k\to s\in(\rho,1)$ the column limits for $U,\widetilde V$ have symbols $F=F_1^z$ and $G=F_2^z(\theta+\pi/2)$, with $F_\nu$ defined as in Section~\ref{sec:5} for $w_\nu$. Indeed each entry of the second matrix acquires the factor $\ii^{r-l}$ in (7).

\smallskip\noindent\textbf{Step 2. Solve two equations.}
Let $\mathcal T=\mathcal T_{\tau/2}$ and $\zeta_l=e^{\tau l/2}$. Denote the coefficients of $\log F$ and $\log G$ by $\beta_{1,l}$ and $\beta_{2,l}$. With $b_{\nu,l}$ the orbit coefficients of $b_\nu$ before deformation and rotation, they are
\[
 \beta_{1,l}=z b_{1,l},\qquad
 \beta_{2,l}=z\,\ii^l b_{2,l}.
\]
The diagonal of the inverse now tends to $\zeta_l$ because singular values are the square roots of the levels used in (8). To obtain a common trial pair for the inverse and its adjoint we solve
\[
 F a_1=\Lambda\mathcal T a_2,\qquad G a_2=\Lambda\mathcal T a_1 .
\]
Write $a_\nu=e^{g_\nu}$. Equating constant coefficients of the additive equations gives
\[
 \log\Lambda=(\beta_{1,0}+\beta_{2,0})/2,\qquad
 g_{1,0}=-g_{2,0}=(\beta_{2,0}-\beta_{1,0})/4 .
\]
For each $l\ne0$ the additive equations are
\[
 \begin{pmatrix}-1&\zeta_l\\\zeta_l&-1\end{pmatrix}
 \binom{g_{1,l}}{g_{2,l}}=
 \binom{\beta_{1,l}}{\beta_{2,l}} .
\]
At zero frequency the two equations constrain only the difference of the constants. The choice above fixes their sum to zero, which simply sets the common scale.
For $l\ne0$ the remaining equations have solution
\[
 g_{1,l}=\frac{\beta_{1,l}+\zeta_l \beta_{2,l}}{(\zeta_l)^2-1},
 \qquad g_{2,l}=\frac{\zeta_l \beta_{1,l}+\beta_{2,l}}{(\zeta_l)^2-1}.
\]
After multiplication by $\max(1,\zeta_l)$ their absolute values are bounded by a constant depending on $\tau$ times $|\beta_{1,l}|+|\beta_{2,l}|$. The argument of Section~\ref{sec:6} justifies exponentiation and truncation in the graph norm of $\mathcal T$. Translation leaves the mean of $\log F_2^z$ unchanged.

\smallskip\noindent\textbf{Step 3. Return to the finite singular values.}
The inverse $L$ need not be Hermitian. We use the identity
\[
 \begin{pmatrix}0&L^*\\ L&0\end{pmatrix}^2
 =\begin{pmatrix}L^*L&0\\0&LL^*\end{pmatrix}
\]
to pair the two trial vectors. The eigenvalues of the matrix on the left before squaring are the positive and negative singular values of $L$. A positive target therefore determines which sign to use.
For trial sequences $a_1,a_2$ truncated and centered at $k$, the residual of the Hermitian matrix
$\left(\begin{smallmatrix}0&L^*\\ L&0\end{smallmatrix}\right)$
at $\Lambda^{-1}$ on $(U^{1/2}a_1,\widetilde V^{1/2}a_2)$ is
\[
 \begin{pmatrix}
 U^{-1/2}(R^{-1/2}a_2-\Lambda^{-1}U a_1)\\
 \widetilde V^{-1/2}(R^{-1/2}a_1-\Lambda^{-1}\widetilde V a_2)
 \end{pmatrix}.
\]
As in Section~\ref{sec:6}, first take $N\to\infty$ at fixed cutoff, then increase the cutoff. The residual tends to zero relative to the trial norm. Since the target is positive and bounded away from zero, the nearby eigenvalue is a positive singular value of $L$. Inverting and squaring gives the predicted relative value $\Lambda^2$.

If $s_k\to1$, take $a_\nu=e^{g_{\nu,0}}e_k$ using $\beta_{\nu,0}=z\log w_\nu(1/2)$. Both weights act on $e_k$ up to $o(1)$ by the corresponding scalar, also after diagonal phase conjugation. The constant equations therefore give the same conclusion. Subsequence compactness yields uniform existence. 

\smallskip\noindent\textbf{Step 4. Identify the index.}
The mean of the shifted second symbol equals the original mean by translation invariance of the angle integral. Thus the candidate log shift is
\[
 2\log\Lambda=\beta_{1,0}+\beta_{2,0}
 =z\mu_s(b_1+b_2).
\]
The factor two comes from squaring a singular value. Varying the two weights in succession bounds the Lipschitz constant for the ordered log levels by $\sum_\nu\|\log w_\nu\|_\infty$, using the column Gram matrix for one variation and the row Gram matrix for the other. Lemma \ref{label} fixes the label. The same bound allows uniform approximation of both log weights. This proves (10). \hfill$\square$

\subsection{Numerical comparison}
For $M=4N$ we compute a complex singular value decomposition with $2N+45$ decimal digits. The weights are those in Section~\ref{sec:8}. Write $D_{12}$ for the measured two-weight log shift minus the sum of the two measured single-weight shifts.
\begin{center}
\small
\begin{tabular}{rr rrrr}\toprule
$N$&$k$&Log shift&Prediction (10)&Error&$D_{12}$\\\midrule
80&64&.96903111&.97099922&$-.00196811$&$-1.1\cdot10^{-7}$\\
80&72&.96480158&.96711538&$-.00231380$&$-9\cdot10^{-9}$\\
80&80&.96237286&.96512368&$-.00275082$&$|D_{12}|<10^{-8}$\\
120&96&.96958741&.97090413&$-.00131671$&$-7\cdot10^{-8}$\\
120&110&.96497989&.96657363&$-.00159374$&$|D_{12}|<10^{-8}$\\
120&120&.96326616&.96510822&$-.00184206$&$|D_{12}|<10^{-8}$\\\bottomrule
\end{tabular}
\end{center}
The small interaction defect is visible only at higher precision. Single-weight shifts were retained to nine decimal places, limiting the resolution of the subtraction. Formula (10) establishes $D_{12}=o(1)$ and leaves the smaller observed scale unexplained.

\section{Relation to earlier work}\label{sec:10}
The common eigenbasis and its computational uses are classical topics in the theory of discrete prolate sequences \cite{grun,jain,xu,dir}. Results on the distribution of periodic concentration eigenvalues \cite{zhu} describe the transition at fixed thresholds. Conditioning estimates \cite{barnett,shah} address the extremal singular values. The description of \cite{iy} concerns fixed edge indices and fixed differences in block dimensions. We use no assertion from that manuscript.

The comparison here concerns the same ordered index before and after weighting, including indices growing proportionally to $N$. The inverse local problem is related to the Hankel comparison in \cite{hankel}. In the Fourier problem the finite phase, the gap and the common time coordinate allow us to treat row and column gains together. We do not claim an absolute asymptotic formula for the smallest unweighted singular value.

\paragraph{Use of AI.}
ChatGPT assisted with derivations, drafting and computations. Claude reviewed the proofs in the fourth English draft and independently reproduced the example for $N=8$ and the numerical tables for $N=80$. The present revision clarifies the exposition and notation. These checks do not constitute formal verification or peer review.

\end{document}